\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\mathrm{d}}
\renewcommand{\Re}{\operatorname{Re}}

\newcommand{\FP}{\operatorname{FP}}
\newcommand{\GK}{\cite{GK}}

\begin{document}

\title[The error term of Granville and Koukoulopoulos: a correction]{On the sharpness of the error term in
Granville and Koukoulopoulos's extension of the LSD method: a correction}

\author{Vincent Mele}
\email{math@mele.law}
\thanks{E-mail: \href{mailto:math@mele.law}{math@mele.law}. ORCID: \url{https://orcid.org/0009-0003-1099-9225}.}
\date{Preprint, version of 2 January 2027; not peer reviewed. DOI: \href{https://doi.org/10.5281/zenodo.25908297}{10.5281/zenodo.25908297}}


\begin{abstract}
Granville and Koukoulopoulos proved that if a multiplicative function $f$ with $|f|\le\tau_k$ satisfies
$\sum_{p\le x}f(p)\log p=\alpha x+O(x/(\log x)^A)$, then its partial sums have an asymptotic expansion in
powers of $\log x$ with error $O(x(\log x)^{k-1-A})$ when $A\notin\Z$. To show that this error term cannot be
improved, they stated (their Theorem~9 and Corollary~8) that for every non-integral $A$ there is such an $f$
whose partial sums equal the main terms plus $(\gamma+o(1))\,x(\log x)^{\alpha-1-A}$ with $\gamma\neq0$. We
show that no such $f$ exists when $\alpha-A$ is a non-positive integer, for example when $\alpha=A=1/2$: at
these points, if the ratio of the remainder to $x(\log x)^{\alpha-1-A}$ is bounded, its integral with
respect to $\dd\log\log x$ is bounded. Away from these points their
construction gives the stated form, with $\gamma=\lambda_0\Gamma(-A)/\Gamma(\alpha-A)$, where $\lambda_0\ne0$ is an
explicit constant of the construction, and we give a corrected proof. At the exceptional points the error term is
still best possible in the sense of an
$\Omega$-result: a variant of their construction with oscillating prime values gives a remainder
$(2\Re(\gamma_1(\log x)^{i\tau})+o(1))\,x(\log x)^{\alpha-1-A}$ with $\gamma_1\ne0$. Their main theorem is
not affected.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The statements as printed}

Let $f$ be a multiplicative function with Dirichlet series $F(s)=\sum_{n\ge1}f(n)n^{-s}$ and partial sums
$S_f(x)=\sum_{n\le x}f(n)$. For $z\in\C$ let $\tau_z$ be the multiplicative function with Dirichlet series
$\zeta(s)^z$, and let $\Lambda_f$ be defined by $f\log=f*\Lambda_f$. We quote from the published version of
Granville and Koukoulopoulos \cite{GK} (the page numbers are those of the journal; the arXiv version
\cite{GKarx} has the same statements and proof). Their hypothesis is \cite[(1.2), p.~288]{GK}
\begin{equation}\label{eq:H}
\sum_{p\le x}f(p)\log p=\alpha x+O\Bigl(\frac{x}{(\log x)^A}\Bigr)\qquad(x\ge2)\tag{H}
\end{equation}
``for some $\alpha\in\C$ and some $A>0$'' (the summation variable is printed as $n\le x$; it is $p\le x$). We
write \eqref{eq:H} with its parameters as $(\mathrm H_{\alpha,A})$. Throughout, $J$ is the largest integer
$<A$, and $c_j,\tilde c_j$ ($j\le J$) are the Taylor coefficients at $s=1$ of $(s-1)^\alpha F(s)$ and
$(s-1)^\alpha F(s)/s$, which exist because these functions have a $C^J$-continuation to $\Re s\ge1$
\cite[(1.3) and Sect.~2]{GK}. Their main theorem is the following.

\begin{quote}
\textbf{Theorem 1} \cite[p.~289]{GK}. \emph{Let $f$ be a multiplicative function satisfying \textup{(1.2)}
and such that $|f|\le\tau_k$ for some positive real number $k$. If $J$ is the largest integer $<A$, and the
coefficients $c_j$ and $\tilde c_j$ are defined by \textup{(1.3)}, then} [\dots]
\[
\sum_{n\le x}f(n)=x\sum_{j=0}^J\tilde c_j\frac{(\log x)^{\alpha-j-1}}{\Gamma(\alpha-j)}
+O\bigl(x(\log x)^{k-1-A}(\log\log x)^{\mathbf 1_{A=J+1}}\bigr).\qquad\text{(1.5)}
\]
\end{quote}

Section~6 of \GK, ``The error term in Theorem~1 is necessary'', states ``We will show that the error term
in Theorem 1.2 is optimal, when $\alpha$ is a non-negative real number and $A$ is not an integer'' (p.~311; the
paper has no Theorem~1.2, and the estimate (1.5) of Theorem~1 is meant), and continues (p.~312):

\begin{quote}
\textbf{Corollary 8.} \emph{Let $\alpha=k$ and $A$ be given real numbers with $\alpha\ge1$, where $A>0$ is
not an integer and let $J$ be the largest integer $<A$. There exists a multiplicative function $f$
satisfying \textup{(1.2)} and the inequality $|f|\le\tau_k$, and coefficients $\tilde c_j$ defined by
\textup{(1.3)}, as well as $\gamma\neq0$, such that}
\[
\sum_{n\le x}f(n)=x\sum_{j=0}^J\tilde c_j\frac{(\log x)^{\alpha-j-1}}{\Gamma(\alpha-j)}
+(\gamma+o_{x\to\infty}(1))\,x(\log x)^{k-1-A}.
\]
This follows easily from the following theorem:

\textbf{Theorem 9.} \emph{Let $\alpha\in\C$ and $A>|\alpha|-\Re(\alpha)$. There exists a multiplicative
function $f$ satisfying \textup{(1.2)} and the inequality $|\Lambda_f|\le\max\{|\alpha|,1\}\Lambda$, and for
which there exist coefficients $\beta_j$, $j<A$, and $\gamma\neq0$ such that}
\[
\sum_{n\le x}f(n)=x\sum_{0\le j<A}\beta_j\frac{(\log x)^{\alpha-j-1}}{\Gamma(\alpha-j)}
+(\gamma+o_{x\to\infty}(1))\,x(\log x)^{\alpha-1-A}.
\]
\end{quote}
The introduction states the result for non-integral $A$ (p.~289): ``there are examples of such $f$ with a term of
size $\gg
x(\log x)^{\Re(\alpha)-1-A}$ in their asymptotic expansion, for arbitrary $\alpha\in\C\setminus\Z_{\le0}$ and
arbitrary positive non-integer $A>|\alpha|-\Re(\alpha)$. We deduce in Corollary~8 that the error term in
(1.5) is therefore best possible when $\alpha=k$ is a positive real number, and $A$ is not an integer.'' If ``a
term of size $\gg$'' is read as an $\Omega$-statement, the first of these sentences holds in its whole range, by
Theorems~\ref{thm:corrected} and~\ref{thm:exceptional} below (at an exceptional point $\alpha$ is real); what fails
is the form $(\gamma+o(1))$ with $\gamma\neq0$. De la Bret\`eche and Tenenbaum recall the result in the same range
\cite[Sect.~2, p.~4]{BT}.

We read ``$f$ satisfying (1.2)'' as $(\mathrm H_{\alpha,A})$ with the $\alpha$ and $A$ of the statement. This
is the reading the paper needs: Corollary~8 is meant to show that the error term of (1.5) is optimal for the
same $A$, and the construction of \cite[p.~312]{GK} is built for exactly this $A$.

\subsection{Results}

Call $(\alpha,A)$ an \emph{exceptional point} if $A>0$, $A\notin\Z$ and $\alpha-A\in\Z_{\le0}$, that is,
$\alpha=A-n$ with $n\in\Z_{\ge0}$. Such an $\alpha$ is real and not an integer, and $A>|\alpha|-\Re\alpha$
holds exactly when $n<3A/2$. Examples are $(\tfrac12,\tfrac12)$, $(\tfrac32,\tfrac32)$, $(\tfrac12,\tfrac32)$
and $(-\tfrac12,\tfrac32)$.

\begin{theorem}\label{thm:obstruction}
Let $(\alpha,A)$ be an exceptional point, $\alpha=A-n$. Let $f$ be multiplicative with $|f|\le\tau_k$ for
some $k>0$, satisfying $(\mathrm H_{\alpha,A})$. Let $b_0,\dots,b_J\in\C$, and define $h$ on $[1,\infty)$ by
\begin{equation}\label{eq:hdef}
S_f(x)=x\sum_{j=0}^Jb_j(\log x)^{\alpha-1-j}+x(\log x)^{\alpha-1-A}\,h(\log x)\qquad(x\ge\ee).\tag{R}
\end{equation}
\begin{enumerate}[label=(\alph*)]
\item If $h$ is bounded, then $\int_1^Uh(u)\,\dd u/u=O(1)$ as $U\to\infty$.
\item If $h(u)\to\gamma$ as $u\to\infty$, then $\gamma=0$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:false}
Theorem~9 of \GK\ is false at every exceptional point $(\alpha,A)$ with $A>|\alpha|-\Re\alpha$, for example
at $\alpha=A=1/2$. Corollary~8 of \GK\ is false whenever $k-A\in\Z_{\le0}$, for example at $(k,A)=(3/2,3/2)$
and $(3/2,5/2)$.
\end{corollary}

Away from the exceptional points, the construction of \GK\ does what it is meant to do. Let $\theta=\arg\alpha$
($\theta=0$ if $\alpha=0$), $\eps\in[0,1]$, and let $f$ be the multiplicative function with Dirichlet series
$\prod_p(1-p^{-s})^{-\alpha_p}$, where
\begin{equation}\label{eq:GKf}
\alpha_p=\alpha-\ee^{i\theta}\Bigl(\frac{\log2}{\log p}\Bigr)^A\ (p>2),\qquad \alpha_2=\alpha-\ee^{i\theta}(1-\eps)\tag{C}
\end{equation}
\cite[p.~312]{GK}. Write $f=\tau_\alpha*g$, $G(s)=\sum_mg(m)m^{-s}$ and $\lambda_0=-\ee^{i\theta}(\log2)^AG(1)$.

\begin{theorem}[corrected form of Theorem~9]\label{thm:corrected}
Let $\alpha\in\C$, let $A>0$ with $A\notin\Z$ and $A>|\alpha|-\Re\alpha$, and let $\eps\in[0,1]$. The
function \eqref{eq:GKf} satisfies $(\mathrm H_{\alpha,A})$ and $|\Lambda_f|\le\max\{|\alpha|,1\}\Lambda$,
$G(1)\ne0$, and
\[
S_f(x)=x\sum_{j=0}^J\tilde c_j\frac{(\log x)^{\alpha-j-1}}{\Gamma(\alpha-j)}+(\gamma+o(1))\,x(\log x)^{\alpha-1-A},
\qquad \gamma=\lambda_0\,\frac{\Gamma(-A)}{\Gamma(\alpha-A)} .
\]
So $\gamma\ne0$ exactly when $(\alpha,A)$ is not exceptional, and Theorem~9 and Corollary~8 hold as printed for
non-integral $A$ at every point that is not exceptional.
\end{theorem}

Here and below $1/\Gamma$ is the entire function; terms with $1/\Gamma(\alpha-j)=0$ vanish. At the exceptional
points the error term of \cite[(1.5)]{GK} is still best possible, but only in the sense of an $\Omega$-result. Let
$\tau\in\R\setminus\{0\}$ and replace \eqref{eq:GKf}, for $p>2$, by
\begin{equation}\label{eq:oscf}
\alpha_p=\alpha-\ee^{i\theta}\Bigl(\frac{\log2}{\log p}\Bigr)^A\,\frac{1+\cos(\tau\log\log p)}{2}\qquad(p>2),\tag{C$_\tau$}
\end{equation}
keeping $\alpha_2$.

\begin{theorem}[the exceptional points]\label{thm:exceptional}
Let $\alpha\in\R$, let $A>0$ with $A\notin\Z$ and $A>|\alpha|-\alpha$, let $\eps\in[0,1]$ and $\tau\ne0$. The
function defined by \eqref{eq:oscf} satisfies $(\mathrm H_{\alpha,A})$ and $|\Lambda_f|\le\max\{|\alpha|,1\}
\Lambda$, its constant $\lambda=-\ee^{i\theta}(\log2)^AG(1)$ is real and nonzero, and
\[
S_f(x)=x\sum_{j=0}^J\tilde c_j\frac{(\log x)^{\alpha-j-1}}{\Gamma(\alpha-j)}
+\Bigl(\gamma_0+2\Re\bigl(\gamma_1(\log x)^{i\tau}\bigr)+o(1)\Bigr)\,x(\log x)^{\alpha-1-A},
\]
with $\gamma_0=\tfrac12\lambda\Gamma(-A)/\Gamma(\alpha-A)$ and
$\gamma_1=\tfrac14\lambda\Gamma(-A+i\tau)/\Gamma(\alpha-A+i\tau)\neq0$.
\end{theorem}

At an exceptional point $\gamma_0=0$, so the remainder is $\Omega(x(\log x)^{\alpha-1-A})$, with
$\limsup$ of its ratio to $x(\log x)^{\alpha-1-A}$ equal to $2|\gamma_1|$, while the integral of that ratio
with respect to $\dd\log\log x$ is bounded, as Theorem~\ref{thm:obstruction}(a) requires. For $\alpha=k\ge1$ we have $|\Lambda_f|\le k\Lambda$, hence
$|f|\le\tau_k$ (Lemma~\ref{lem:dom}). So Theorems~\ref{thm:corrected} and~\ref{thm:exceptional} give:

\begin{corollary}[corrected form of Corollary~8]\label{cor:cor8}
Let $k\ge1$ and $A>0$ with $A\notin\Z$. There is a multiplicative $f$ with $|f|\le\tau_k$ satisfying
$(\mathrm H_{k,A})$ such that $S_f(x)-x\sum_{j\le J}\tilde c_j(\log x)^{k-j-1}/\Gamma(k-j)$ is not
$o(x(\log x)^{k-1-A})$. If $k-A\notin\Z_{\le0}$, $f$ can be chosen so that this difference is
$(\gamma+o(1))x(\log x)^{k-1-A}$ with $\gamma\ne0$; if $k-A\in\Z_{\le0}$, no such $f$ exists, and $f$ can be
chosen so that the difference is $(2\Re(\gamma_1(\log x)^{i\tau})+o(1))x(\log x)^{k-1-A}$ with $\gamma_1\ne0$.
\end{corollary}

So the conclusion that \GK\ draw from Corollary~8, that the error term in \cite[(1.5)]{GK} is best possible for $\alpha=k$
and $A\notin\Z$, stands; what fails at the exceptional points is the form $(\gamma+o(1))$ with $\gamma\neq0$.
Section~\ref{sec:integral} records what we know for integral $A$, which Theorem~9 also covers.
Theorem~\ref{thm:obstruction} and Corollary~\ref{cor:false} are formalised in Lean; Appendix~\ref{app:lean} says what
the formal proof covers and what it rests on.

\subsection{Where the printed proof goes wrong}

The defect is in the computation of $\gamma$ \cite[pp.~315--317]{GK}. The proof splits $S_f$ by the hyperbola
method, with cut-off $x^\vartheta$, expands $(\log(x/n))^{\alpha-j-1}$ binomially and keeps the terms $i\le J$; but for $i>A$ the sums
$\sum_{n\le x^\vartheta}g(n)(\log n)^i/n$ grow like $(\log x)^{i-A}$, and every such $i$ contributes at the order of
$\gamma$. With these terms kept, the coefficient of $x(\log x)^{\alpha-1-A}$ is $\lambda_0\Gamma(-A)/\Gamma(\alpha-A)$,
independent of the hyperbola parameter, and the closing argument (``$\gamma$ is a linear function in $G(1)$
\dots\ Choosing an appropriate value of $\eps$, we may ensure that $\gamma\ne0$'', p.~317) cannot create a
nonzero value where $1/\Gamma(\alpha-A)=0$. Remark~\ref{rem:changes} lists the changes in detail.

\subsection*{Credit} The method, the construction \eqref{eq:GKf} and the lemmas we use are those of Granville
and Koukoulopoulos \GK. This note corrects the range of their Theorem~9 and Corollary~8 and the computation of
$\gamma$; it does not touch their method or their Theorem~1. The variant \eqref{eq:oscf} is a small
modification of their construction.

\section{The obstruction at the exceptional points}\label{sec:obstruction}

Throughout this section $\sigma>1$ is real, $w=\sigma-1\to0^+$, and $(\alpha,A)$ is an exceptional point,
$\alpha=A-n$, so that $J<A<J+1$ and $\alpha-1-A=-n-1$.

\begin{lemma}\label{lem:dom}
If $|\Lambda_f|\le K\Lambda$ for a real $K>0$, then $|f|\le\tau_K$.
\end{lemma}

\begin{proof}
For $\sigma>1$, $F(s)=\exp(\sum_{m\ge2}\Lambda_f(m)m^{-s}/\log m)$, since both sides are Dirichlet series with
constant term $1$ and the same logarithmic derivative. The coefficients of the exponential of a Dirichlet
series $D$ with $D$'s constant term $0$ are bounded in modulus by those of $\exp(|D|)$, where $|D|$ has the
moduli of the coefficients of $D$; and $\exp(K\sum_m\Lambda(m)m^{-s}/\log m)=\zeta(s)^K$.
\end{proof}

\begin{lemma}[the hypothesis, transformed]\label{lem:step1}
Let $A>0$, $A\notin\Z$, $\alpha\in\C$, and let $f$ be multiplicative with $|f|\le\tau_k$ satisfying
$(\mathrm H_{\alpha,A})$. There is a polynomial $P$ of degree at most $J$ with
$F(1+w)=w^{-\alpha}\bigl(P(w)+O(w^A)\bigr)$ as $w\to0^+$.
\end{lemma}

\begin{proof}
As in \cite[Sect.~2]{GK}, write $f=\tau_f*R_f$, where $\tau_f$ has Dirichlet series
$F_1(s)=\prod_p(1-p^{-s})^{-f(p)}$. Then $R_f(p)=0$, $|R_f|\le\tau_{2k}$ (because $|\tau_{-f}(p^\nu)|\le
\tau_k(p^\nu)$), so $R_f$ is supported on square-full integers and its Dirichlet series $F_2$ is analytic for
$\Re s>1/2$; in particular $F_2(1+w)=T(w)+O(w^{J+1})$ with $T$ a polynomial of degree at most $J$ (it may
vanish at $0$). Since $J+1>A$, it suffices to prove the claim for $F_1$.

We have $\log F_1(s)=\sum_pf(p)p^{-s}+\sum_p\sum_{\nu\ge2}f(p)p^{-\nu s}/\nu$, and the double sum is analytic for
$\Re s>1/2$ since $|f(p)|\le k$. Next, $\sum_pp^{-s}=\log((s-1)\zeta(s))-\log(s-1)+(\text{analytic for }\Re
s>1/2)$, and $(s-1)\zeta(s)$ is analytic and nonzero near $1$. So
$\log F_1(1+w)=-\alpha\log w+\sum_p(f(p)-\alpha)p^{-1-w}+E_1(w)$ with $E_1$ analytic at $0$.

Let $R(t)=\sum_{p\le t}(f(p)-\alpha)$. By $(\mathrm H_{\alpha,A})$ and the prime number theorem,
$\sum_{p\le t}(f(p)-\alpha)\log p\ll t(\log t)^{-A}$, and partial summation gives $R(t)\ll t(\log t)^{-A-1}$.
Hence, with $r(u)=R(\ee^u)\ee^{-u}\ll(1+u)^{-A-1}$,
\[
\sum_p\frac{f(p)-\alpha}{p^{\sigma}}=\sigma\int_2^\infty\frac{R(t)}{t^{\sigma+1}}\,\dd t
=\sigma\int_0^\infty r(u)\ee^{-wu}\,\dd u .
\]
Write $\ee^{-t}=\sum_{j\le J}(-t)^j/j!+\rho(t)$, where $|\rho(t)|\le t^{J+1}/(J+1)!$ for $t\ge0$ and
$|\rho(t)|\ll t^J$ for $t\ge1$. The moments $\int_0^\infty r(u)u^j\,\dd u$, $j\le J$, converge absolutely
because $J<A$, and
\[
\int_0^\infty|r(u)\rho(wu)|\,\dd u\ll w^{J+1}\int_0^{1/w}(1+u)^{J-A}\,\dd u+w^J\int_{1/w}^\infty u^{J-A-1}\,\dd u\ll w^A,
\]
because $J-A\in(-1,0)$. So $\log F_1(1+w)=-\alpha\log w+D(w)+O(w^A)$ with $D$ a polynomial of degree at most $J$
(the analytic parts are expanded to order $J$, with remainder $O(w^{J+1})=O(w^A)$). Exponentiating,
$F_1(1+w)=w^{-\alpha}\ee^{D(w)}(1+O(w^A))=w^{-\alpha}(P_1(w)+O(w^A))$, $P_1$ the Taylor polynomial of
$\ee^{D}$ of degree $J$.
\end{proof}

For $n\in\Z_{\ge0}$ let
\[
\varphi_n(t)=n!\,(-t)^{-n}\Bigl(\ee^{-t}-\sum_{k<n}\frac{(-t)^k}{k!}\Bigr)=\sum_{m\ge0}\frac{n!\,(-t)^m}{(m+n)!}
\qquad(t>0),
\]
so that $\ee^{-t}=\sum_{k<n}(-t)^k/k!+(-t)^n\varphi_n(t)/n!$. Since $n!/(m+n)!\le1/m!$, we have
$|\varphi_n(t)-1|\le(\ee-1)t$ for $0<t\le1$; for $t\ge1$, $|\varphi_n(t)|\le n!\,t^{-n}(1+\sum_{k<n}t^k/k!)\le(n+1)!/t$
(and $\varphi_0(t)=\ee^{-t}\le1/t$).

\begin{lemma}\label{lem:laplace}
For $\beta\in\C\setminus\Z_{\le0}$ and $w>0$, $\int_1^\infty u^{\beta-1}\ee^{-wu}\,\dd u=\Gamma(\beta)w^{-\beta}
-\sum_{m\ge0}(-w)^m/(m!(\beta+m))$; the series is an entire function of $w$.
\end{lemma}

\begin{proof}
For $\Re\beta>0$ this is $\Gamma(\beta)w^{-\beta}-\int_0^1u^{\beta-1}\ee^{-wu}\,\dd u$ with the integral expanded.
For fixed $w>0$ both sides are analytic in $\beta\in\C\setminus\Z_{\le0}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
(a) Since $|S_f(x)|\le\sum_{n\le x}\tau_k(n)\ll x(\log x)^{k-1}$, we have $F(\sigma)=\sigma\int_1^\infty
S_f(x)x^{-\sigma-1}\,\dd x$ for $\sigma>1$. The integral over $[1,\ee]$ is entire in $\sigma$. On $x\ge\ee$ put
$x=\ee^u$ and insert \eqref{eq:hdef}:
\[
\int_\ee^\infty\frac{S_f(x)}{x^{\sigma+1}}\,\dd x=\sum_{j=0}^Jb_j\int_1^\infty u^{\alpha-1-j}\ee^{-wu}\,\dd u
+\int_1^\infty h(u)u^{-n-1}\ee^{-wu}\,\dd u .
\]
The numbers $\alpha-j$ are not integers, so by Lemma~\ref{lem:laplace} the first sum is
$\sum_jb_j\Gamma(\alpha-j)w^{j-\alpha}$ plus an entire function. In the second integral insert the expansion of
$\ee^{-wu}$ above:
\[
\int_1^\infty h(u)u^{-n-1}\ee^{-wu}\,\dd u=\sum_{k<n}\frac{(-w)^k}{k!}\mu_k+\frac{(-w)^n}{n!}H(w),
\]
with $\mu_k=\int_1^\infty h(u)u^{k-n-1}\,\dd u$ and $H(w)=\int_1^\infty h(u)\varphi_n(wu)\,\dd u/u$,
where $\mu_k$ converges absolutely since $n+1-k\ge2$. By the bounds for $\varphi_n$, for $0<w<1$,
\begin{equation}\label{eq:Hw}
\Bigl|H(w)-\int_1^{1/w}h(u)\frac{\dd u}u\Bigr|\le\|h\|_\infty\Bigl(\int_1^{1/w}(\ee-1)w\,\dd u
+\int_{1/w}^\infty\frac{(n+1)!}{wu^2}\,\dd u\Bigr)\le\bigl(2+(n+1)!\bigr)\|h\|_\infty ,
\end{equation}
so in particular $H(w)=O(\log(1/w))$. Multiplying by $\sigma=1+w$ and expanding the analytic parts to order
$n-1$,
\[
F(1+w)=\sum_{j=0}^Jb_j\Gamma(\alpha-j)\bigl(w^{j-\alpha}+w^{j+1-\alpha}\bigr)+Q(w)+\frac{(-w)^n}{n!}H(w)+O(w^n),
\]
with $Q$ a polynomial of degree less than $n$ (for $n=0$, $Q=0$); here $w\cdot w^nH(w)=O(w^n)$. On the other hand
Lemma~\ref{lem:step1} gives $F(1+w)=\sum_{i\le J}p_iw^{i-\alpha}+O(w^{A-\alpha})$, and $A-\alpha=n$.
Subtracting, and moving $b_J\Gamma(\alpha-J)w^{J+1-\alpha}=o(w^n)$ (note $J+1-\alpha=J+1-A+n>n$) to the right,
\[
\sum_{e\in E}d_ew^e+\frac{(-1)^n}{n!}w^nH(w)=O(w^n),\qquad E=\{i-\alpha:0\le i\le J\}\cup\{0,1,\dots,n-1\},
\]
for some $d_e\in\C$. The elements of $E$ are distinct (the first kind are not integers) and all are $<n$
(since $J-\alpha=J-A+n<n$). If some $d_e\ne0$, let $e_*$ be the least such $e$; dividing by $w^{e_*}$ and letting
$w\to0^+$ gives $d_{e_*}=0$, because $w^{n-e_*}H(w)=O(w^{n-e_*}\log(1/w))\to0$. So every $d_e=0$, and then
$H(w)=O(1)$. By \eqref{eq:Hw}, $\int_1^{1/w}h(u)\,\dd u/u=O(1)$ as $w\to0^+$, which is (a).

(b) $h$ is locally bounded on $[1,\infty)$ (because $S_f$ is bounded on bounded sets) and has a limit, so it is
bounded, and $\int_1^Uh(u)\,\dd u/u=\gamma\log U+o(\log U)$. By (a) this is bounded, so $\gamma=0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:false}]
In Theorem~9 the function $f$ satisfies $|\Lambda_f|\le K\Lambda$ with $K=\max\{|\alpha|,1\}$, hence $|f|\le\tau_K$
(Lemma~\ref{lem:dom}), and $(\mathrm H_{\alpha,A})$. Its conclusion is \eqref{eq:hdef} with
$b_j=\beta_j/\Gamma(\alpha-j)$ and $h(u)\to\gamma$ (the sum over $0\le j<A$ is the sum over $j\le J$). By
Theorem~\ref{thm:obstruction}(b), $\gamma=0$, contrary to $\gamma\ne0$. Corollary~8 is the case $|f|\le\tau_k$,
$\alpha=k$; its exceptional points are those with $A-k\in\Z_{\ge0}$, which forces $k\notin\Z$.
\end{proof}

\begin{remark}
The hypothesis $A\notin\Z$ enters through the error $O(w^A)$ in Lemma~\ref{lem:step1} and, since
$\alpha=A-n$, through $\alpha\notin\Z$ (Lemma~\ref{lem:laplace} and the distinctness of the exponents in $E$); for integral $A$ the
same computation gives $O(w^A\log(1/w))$, as in \cite[(2.5)]{GK}, which absorbs the term $w^nH(w)$. The
hypothesis $\alpha-A\in\Z_{\le0}$ is what makes the remainder term's transform, $w^nH(w)$, collide with the
integral powers of $w$; when $\alpha-A\notin\Z$, the transform of $\gamma x(\log x)^{\alpha-1-A}$ is
$\gamma\Gamma(\alpha-A)w^{A-\alpha}$, a pure power of the size of the error in Lemma~\ref{lem:step1}, and there is
no contradiction.
\end{remark}

\section{The construction and the asymptotic formula}\label{sec:construction}

We treat \eqref{eq:GKf} and \eqref{eq:oscf} together. Let $\alpha\in\C$, $A>0$ with $A\notin\Z$ and
$A>|\alpha|-\Re\alpha$, $\eps\in[0,1]$, and $\theta=\arg\alpha$ ($\theta=0$ if $\alpha=0$). Let
$\mathcal K$ be a finite index set with weights $w_k\ge0$ and exponents $A_k\in\C$ with $\Re A_k=A$, such that
$\sum_kw_k=1$ and $\omega(p):=\sum_kw_k(\log p)^{A-A_k}\in[0,1]$ for every $p>2$. The two cases we need are
$\mathcal K=\{0\}$, $w_0=1$, $A_0=A$ (that is, $\omega=1$, the function \eqref{eq:GKf}), and $\mathcal K=\{0,\pm1\}$,
$w_0=\tfrac12$, $w_{\pm1}=\tfrac14$, $A_{\pm1}=A\mp i\tau$ (then $\omega(p)=\frac12(1+\cos(\tau\log\log p))$, the
function \eqref{eq:oscf}). Define $f$ by $\prod_p(1-p^{-s})^{-\alpha_p}$ with
\[
\alpha_p=\alpha-\ee^{i\theta}\Bigl(\frac{\log2}{\log p}\Bigr)^A\omega(p)\quad(p>2),\qquad
\alpha_2=\alpha-\ee^{i\theta}(1-\eps),
\]
and write $f=\tau_\alpha*g$, $M(x)=\sum_{n\le x}g(n)$, $T(x)=\sum_{n\le x}\tau_\alpha(n)$, $G(s)=\sum_mg(m)m^{-s}$.

\begin{theorem}\label{thm:main}
With this notation, $f$ satisfies $(\mathrm H_{\alpha,A})$ and $|\Lambda_f|\le\max\{|\alpha|,1\}\Lambda$,
$G(1)\ne0$, and, with $\lambda=-\ee^{i\theta}(\log2)^AG(1)$ and $\lambda_k=w_k\lambda$,
\[
S_f(x)=x\sum_{j=0}^J\tilde c_j\frac{(\log x)^{\alpha-j-1}}{\Gamma(\alpha-j)}
+x\sum_{k\in\mathcal K}\lambda_k\frac{\Gamma(-A_k)}{\Gamma(\alpha-A_k)}(\log x)^{\alpha-1-A_k}
+o\bigl(x(\log x)^{\Re\alpha-1-A}\bigr).
\]
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:corrected} and~\ref{thm:exceptional} from Theorem~\ref{thm:main}]
Theorem~\ref{thm:corrected} is the case $\mathcal K=\{0\}$, where $\lambda_0=\lambda$ is the $\lambda_0$ of
Section~\ref{sec:intro}. For Theorem~\ref{thm:exceptional}, $\alpha$ is real, so $\ee^{i\theta}=\pm1$, every
$\alpha-\alpha_p$ is real and $G(1)=\prod_p(1-1/p)^{\alpha-\alpha_p}>0$ (Lemma~\ref{lem:g}), so $\lambda$ is real and
nonzero. The coefficients for $k=0,+1,-1$ are $\frac12\lambda\Gamma(-A)/\Gamma(\alpha-A)=\gamma_0$, $\gamma_1$ and
$\bar\gamma_1$, because $\overline{\Gamma(z)}=\Gamma(\bar z)$, and $(\log x)^{A-A_{\pm1}}=(\log x)^{\pm i\tau}$.
Finally $\gamma_1\ne0$: $\Gamma(-A+i\tau)$ is finite and nonzero, and $1/\Gamma(\alpha-A+i\tau)\ne0$ because
$\alpha-A+i\tau\notin\R$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cor8}]
For $\alpha=k\ge1$ we have $\theta=0$, and $\alpha_p\in[k-1,k]$ for every $p$, so
$|\Lambda_f|\le k\Lambda$ and $|f|\le\tau_k$ by Lemma~\ref{lem:dom}. If $k-A\notin\Z_{\le0}$ use
Theorem~\ref{thm:corrected}. If $k-A\in\Z_{\le0}$, Theorem~\ref{thm:obstruction}(b) excludes the form
$(\gamma+o(1))$ with $\gamma\ne0$, and Theorem~\ref{thm:exceptional} gives the oscillating form, whose ratio to
$x(\log x)^{k-1-A}$ has $\limsup$ equal to $2|\gamma_1|>0$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

We use three results of \GK\ and one of the classical LSD method.

\begin{lemma}[{\cite[Lemma~10 and (6.1), (6.3)]{GK}, with $\omega$}]\label{lem:g}
\begin{enumerate}[label=(\roman*)]
\item The function $f$ satisfies $(\mathrm H_{\alpha,A})$, and $|\alpha_p|\le\max\{|\alpha|,1\}$ for every
prime $p$, so that $|\Lambda_f|\le\max\{|\alpha|,1\}\Lambda$; $|g|\le1$, $|g(p)|\le(\log2/\log p)^A$ and $\sum_m|g(m)|/m<\infty$;
and $G(1)=\prod_p(1-1/p)^{\alpha-\alpha_p}\ne0$.
\item $\sum_{n\le x}|g(n)|\ll x(\log x)^{-A-1}$ for $x\ge2$.
\item There are constants $\lambda_{k,j}$, with $\lambda_{k,0}=\lambda_k=w_k\lambda$, such that for $x\ge3$
\[
M(x)=\sum_{k\in\mathcal K}\sum_{j=0}^J\lambda_{k,j}\frac{x}{(\log x)^{A_k+1+j}}
+O\Bigl(\frac{x(\log\log x)^{2A+1}}{(\log x)^{2A+1}}\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $\sum_{p\le x}(\alpha_p-\alpha)\log p\ll\sum_{p\le x}(\log p)^{1-A}\ll x(\log x)^{-A}$, which with the prime
number theorem gives $(\mathrm H_{\alpha,A})$. We have $\alpha_p=\alpha-\ee^{i\theta}t_p$ with $t_p\in[0,1]$,
so $|\alpha_p|=\bigl||\alpha|-t_p\bigr|\le\max\{|\alpha|,1\}$; and $\Lambda_f(p^\nu)=\alpha_p\log p$. The bounds on
$g$, which has $g(p^\nu)=\binom{\alpha_p-\alpha+\nu-1}{\nu}$ with $|\alpha_p-\alpha|\le1$, and
$\sum|g(m)|/m<\infty$ are those of \cite[p.~313, (6.1)]{GK}. Then $G(1)$ is the absolutely convergent Euler
product of the nonzero factors $(1-1/p)^{\alpha-\alpha_p}$, and $\sum_p|\alpha-\alpha_p||\log(1-1/p)|\ll
\sum_p(\log p)^{-A}/p<\infty$, so $G(1)\ne0$.

(ii) and (iii) are \cite[(6.3) and Lemma~10]{GK}. Their proof uses only $|g|\le1$, $|g(p)|\le(\log2/\log p)^A$
and, for the main term, the sum $\sum_{y<p\le X}g(p)$. With
$g(p)=-\ee^{i\theta}(\log2)^A\sum_kw_k(\log p)^{-A_k}$, each term is treated as in \cite[p.~314]{GK}. By the prime
number theorem,
\[
\sum_{y<p\le X}(\log p)^{-A_k}=\int_y^X\frac{\dd t}{(\log t)^{A_k+1}}+O\bigl(X\ee^{-c\sqrt{\log X}}\bigr),
\]
and integration by parts expands the integral as $\sum_{j\le J}d_j(A_k)X(\log X)^{-A_k-1-j}+O(X(\log X)^{-2A-1})$
with $d_0=1$; this holds for complex exponents with $\Re A_k=A$. The rest of the proof is unchanged and gives
$\lambda_{k,0}=-\ee^{i\theta}(\log2)^Aw_kG(1)=w_k\lambda$.
\end{proof}

We also use: \emph{the expansion of $T$} \cite[(6.6)]{GK}, \cite[Theorem~II.5.2]{Ten}: for every fixed $L\ge1$,
\begin{equation}\label{eq:T}
T(x)=x\sum_{j<L}\kappa_j(\log x)^{\alpha-1-j}+O\bigl(x(\log x)^{\Re\alpha-1-L}\bigr)\qquad(x\ge2),
\end{equation}
where $\kappa_j=\tilde c_j(\tau_\alpha)/\Gamma(\alpha-j)$, with $\tilde c_j(\tau_\alpha)$ the Taylor coefficients of
$((s-1)\zeta(s))^\alpha/s$ at $s=1$; in particular $\kappa_0=1/\Gamma(\alpha)$, and $T(x)\ll x(\log x)^{\Re\alpha-1}$.
And \emph{Lemma~11 of \GK} (p.~314): for fixed $\ell\in\Z_{\ge0}$ and $z\ge2$,
\begin{equation}\label{eq:L11}
\sum_{m\le z}\frac{\tau_\alpha(m)(\log m)^\ell}{m}=\frac{(\log z)^{\alpha+\ell}}{(\alpha+\ell)\Gamma(\alpha)}+R_\ell(z),
\quad R_\ell(z)\ll\begin{cases}1,&-\Re\alpha<\ell<1-\Re\alpha,\\(\log z)^{\Re\alpha+\ell-1},&\text{otherwise},\end{cases}
\end{equation}
where $(\alpha+\ell)\Gamma(\alpha)$ is read as $(-1)^\ell/\ell!$ when $\alpha=-\ell$. Finally,
$\sum_{m\le z}|\tau_\alpha(m)|/m\le\prod_{p\le z}(1-1/p)^{-|\alpha|}\ll(\log z)^{|\alpha|}$.

\subsection{Finite parts}
Let $k(u)=\sum_{\ell\ge0}k_\ell u^\ell$ be analytic on $|u|<1$ and $c\in\C\setminus\Z_{\le0}$. For any integer
$L>-\Re c$ put
\[
\FP\!\int_0^{1/2}u^{c-1}k(u)\,\dd u=\int_0^{1/2}u^{c-1}\Bigl(k(u)-\sum_{\ell<L}k_\ell u^\ell\Bigr)\dd u
+\sum_{\ell<L}k_\ell\frac{(1/2)^{c+\ell}}{c+\ell}.
\]
This does not depend on $L$, equals the ordinary integral when $\Re c>0$, and is analytic in $c$ and in any
parameter on which $k$ depends analytically.

\begin{lemma}\label{lem:beta}
For $a\in\C\setminus\Z$ and $\alpha\in\C$,
\[
\frac1{\Gamma(\alpha)}\Bigl[\FP\!\int_0^{1/2}u^{a-1}(1-u)^{\alpha-1}\dd u+\FP\!\int_0^{1/2}u^{\alpha-1}(1-u)^{a-1}\dd u\Bigr]
=\frac{\Gamma(a)}{\Gamma(\alpha+a)},
\]
where at $\alpha\in\Z_{\le0}$ the left side is read as its limit, which exists.
\end{lemma}

\begin{proof}
For $\Re a,\Re\alpha>0$ the bracket is $\int_0^1u^{a-1}(1-u)^{\alpha-1}\dd u=\Gamma(a)\Gamma(\alpha)/\Gamma(a+\alpha)$.
Both sides of the identity ``bracket $=\Gamma(a)\Gamma(\alpha)/\Gamma(a+\alpha)$'' are analytic in each of $a$ and
$\alpha$ on $\C\setminus\Z_{\le0}$, so it holds there. The first finite part is entire in $\alpha$; the second
has at most simple poles at $\alpha\in\Z_{\le0}$, which the zeros of $1/\Gamma(\alpha)$ cancel. So the left side
extends to an entire function of $\alpha$, as does $\Gamma(a)/\Gamma(\alpha+a)$.
\end{proof}

\subsection{The first hyperbola sum}
Let $M_0(t)=\sum_k\lambda_k\int_2^t(\log v)^{-A_k-1}\dd v$ for $t\ge2$, $M_0(t)=0$ for $t<2$, and
$E(t)=M(t)-M_0(t)$. Since $\int_2^t(\log v)^{-B-1}\dd v=t(\log t)^{-B-1}+O(t(\log t)^{-\Re B-2})$, Lemma~\ref{lem:g}(iii)
gives $E(t)\ll t(\log t)^{-A-1-\delta}$ for $t\ge2$, with $\delta=\frac12\min\{1,A,J+1-A\}$; and $E(t)=1$ for
$1\le t<2$.

\begin{lemma}\label{lem:U}
For fixed $\beta\in\C$ let $U(\beta)=\sum_{n\le\sqrt x}\frac{g(n)}n\bigl(\log\frac xn\bigr)^\beta$. Then
\[
U(\beta)=\sum_{i\le J}\binom\beta iG^{(i)}(1)(\log x)^{\beta-i}+\sum_k\lambda_kK_k(\beta)(\log x)^{\beta-A_k}
+O\bigl((\log x)^{\Re\beta-A-\delta}\bigr),
\]
with $K_k(\beta)=\FP\!\int_0^{1/2}u^{-A_k-1}(1-u)^\beta\,\dd u$ and $G^{(i)}(1)=\sum_mg(m)(-\log m)^i/m$.
\end{lemma}

\begin{proof}
Write $(\log x-v)^\beta=\sum_{i\le J}\binom\beta i(-v)^i(\log x)^{\beta-i}+\rho(v)$ for $0\le v\le\frac12\log x$,
where $\rho(v)=(\log x)^\beta r(v/\log x)$ and $r(u)=(1-u)^\beta-\sum_{i\le J}\binom\beta i(-u)^i$ satisfies
$|r(u)|\ll u^{J+1}$, $|r'(u)|\ll u^J$ on $[0,\frac12]$. Then
\[
U(\beta)=\sum_{i\le J}\binom\beta i(-1)^i(\log x)^{\beta-i}\sum_{n\le\sqrt x}\frac{g(n)(\log n)^i}n
+\int_{1^-}^{\sqrt x}\frac{\rho(\log t)}t\,\dd M(t).
\]
\emph{The terms $i\le J$.} The series $\sum_ng(n)(\log n)^i/n$ converges absolutely for $i<A$ (by
Lemma~\ref{lem:g}(ii) and partial summation) to $(-1)^iG^{(i)}(1)$. Its tail is
\begin{align*}
\sum_{n>z}\frac{g(n)(\log n)^i}n&=\sum_k\lambda_k\int_z^\infty\frac{(\log t)^{i-A_k-1}}t\dd t+\int_z^\infty\frac{(\log t)^i}t\,\dd E(t)\\
&=\sum_k\lambda_k\frac{(\log z)^{i-A_k}}{A_k-i}+O\bigl((\log z)^{i-A-\delta}\bigr),
\end{align*}
the last integral by parts, with $|\frac{\dd}{\dd t}((\log t)^i/t)|\ll(\log t)^i/t^2$. At $z=\sqrt x$ these terms
give the first sum of the lemma, the polynomial part $\sum_{i\le J}\binom\beta i(-1)^i(1/2)^{i-A_k}/(i-A_k)$ of
$K_k(\beta)$ times $\lambda_k(\log x)^{\beta-A_k}$, and an error $O((\log x)^{\Re\beta-A-\delta})$.

\emph{The remainder.} The part with $\dd M_0$ is
\[
\sum_k\lambda_k\int_{\log2}^{\frac12\log x}\rho(v)v^{-A_k-1}\dd v=\sum_k\lambda_k(\log x)^{\beta-A_k}
\int_{\log2/\log x}^{1/2}r(u)u^{-A_k-1}\dd u,
\]
and $\int_0^{\log2/\log x}|r(u)|u^{-A-1}\dd u\ll(\log x)^{A-J-1}$; the integral over $[0,\frac12]$ is the rest of
$K_k(\beta)$. The part with $\dd E$: since $\rho(0)=0$, integration by parts gives
$\rho(\frac12\log x)E(\sqrt x)/\sqrt x-\int_1^{\sqrt x}E(t)\,\dd(\rho(\log t)/t)$. The first term is
$\ll(\log x)^{\Re\beta-A-1-\delta}$. Since $|\frac{\dd}{\dd t}(\rho(\log t)/t)|\le(|\rho'(\log t)|+|\rho(\log t)|)/t^2
\ll(\log x)^{\Re\beta-J-1}(\log t)^{J}(1+\log t)/t^2$, the integral over $[2,\sqrt x]$ is
\[
\ll(\log x)^{\Re\beta-J-1}\int_2^{\sqrt x}(\log t)^{J-A-\delta}\frac{\dd t}t\ll(\log x)^{\Re\beta-A-\delta},
\]
because $J+1-A-\delta>0$; the integral over $[1,2]$ is $\ll(\log x)^{\Re\beta-J-1}$.
\end{proof}

\subsection{The second hyperbola sum}

\begin{lemma}\label{lem:V}
For fixed $B,\alpha\in\C$ let $V_B=\sum_{m\le\sqrt x}\frac{\tau_\alpha(m)}m\bigl(1-\frac{\log m}{\log x}\bigr)^{-B}$.
There is $\eta=\eta(\alpha)>0$ with
\[
V_B=(\log x)^\alpha\mathcal J_B(\alpha)+O\bigl((\log x)^{\Re\alpha-\eta}\bigr),\qquad
\mathcal J_B(\alpha)=\frac1{\Gamma(\alpha)}\FP\!\int_0^{1/2}u^{\alpha-1}(1-u)^{-B}\dd u .
\]
\end{lemma}

\begin{proof}
Write $(1-u)^{-B}=\sum_{\ell<L}h_\ell u^\ell+r_L(u)$, with $h_\ell=\binom{B+\ell-1}\ell$ and an integer
$L\ge2-\Re\alpha$, $L\ge1$; then $|r_L(u)|\ll u^L$ and $|r_L'(u)|\ll u^{L-1}$ on $[0,\frac12]$.

\emph{The polynomial part.} By \eqref{eq:L11} at $z=\sqrt x$,
$\sum_{\ell<L}h_\ell(\log x)^{-\ell}\sum_{m\le\sqrt x}\tau_\alpha(m)(\log m)^\ell/m$ equals
$(\log x)^\alpha\Gamma(\alpha)^{-1}\sum_{\ell<L}h_\ell(1/2)^{\alpha+\ell}/(\alpha+\ell)$ plus
$O(\sum_{\ell<L}(\log x)^{-\ell}|R_\ell(\sqrt x)|)$. If $-\Re\alpha<\ell<1-\Re\alpha$, then
$(\log x)^{-\ell}=(\log x)^{\Re\alpha-(\Re\alpha+\ell)}$ with $\Re\alpha+\ell>0$; otherwise
$(\log x)^{-\ell}(\log x)^{\Re\alpha+\ell-1}=(\log x)^{\Re\alpha-1}$.

\emph{The remainder.} Let $\phi(t)=r_L(\log t/\log x)/t$, so $\phi(1)=0$, and write $T=T_0+E_T$ with
$T_0(t)=\kappa_0t(\log t)^{\alpha-1}$ for $t\ge2$, $T_0=0$ on $[1,2)$. By \eqref{eq:T} with $L=2$,
$E_T(t)\ll t(\log t)^{\Re\alpha-2}$ for $t\ge2$, and $E_T$ is bounded on $[1,2)$. Then
$\sum_{m\le\sqrt x}\tau_\alpha(m)\phi(m)=\int_{1^-}^{\sqrt x}\phi\,\dd T_0+\int_{1^-}^{\sqrt x}\phi\,\dd E_T$. The
second integral is $\phi(\sqrt x)E_T(\sqrt x)-\int_1^{\sqrt x}E_T\phi'\,\dd t$, and
$|\phi'(t)|\ll t^{-2}(\log x)^{-L}(\log t)^{L-1}(1+\log t)$, so it is
\[
\ll(\log x)^{\Re\alpha-2}+(\log x)^{-L}\int_2^{\sqrt x}(\log t)^{\Re\alpha-2+L}\frac{\dd t}t+(\log x)^{-L}
\ll(\log x)^{\Re\alpha-1},
\]
since $\Re\alpha-2+L>-1$. The first integral is $\phi(2)T_0(2)+\int_2^{\sqrt x}\phi(t)T_0'(t)\,\dd t$, where
$\phi(2)\ll(\log x)^{-L}$ and $T_0'(t)=\kappa_0((\log t)^{\alpha-1}+(\alpha-1)(\log t)^{\alpha-2})$. With $t=\ee^v$,
$v=u\log x$,
\[
\kappa_0\int_{\log2}^{\frac12\log x}r_L\Bigl(\frac v{\log x}\Bigr)v^{\alpha-1}\dd v
=\frac{(\log x)^\alpha}{\Gamma(\alpha)}\int_0^{1/2}r_L(u)u^{\alpha-1}\dd u+O\bigl((\log x)^{-L}\bigr),
\]
because $L+\Re\alpha>0$, and the term with $(\log t)^{\alpha-2}$ is $\ll(\log x)^{-L}\int_{\log2}^{\frac12\log x}
v^{L+\Re\alpha-2}\dd v\ll(\log x)^{\Re\alpha-1}$. Adding the two parts gives
$(\log x)^\alpha\mathcal J_B(\alpha)$, by the definition of the finite part (for $\alpha\in\Z_{\le0}$ both sides
vanish termwise except where \eqref{eq:L11} gives $(-1)^\ell\ell!$, which is the limit defining $\mathcal J_B$).
\end{proof}

\begin{lemma}\label{lem:coeff}
Let $b_v=\sum_{i+j=v}\kappa_j\binom{\alpha-1-j}iG^{(i)}(1)$ for $0\le v\le J$. Then
$b_v=\tilde c_v/\Gamma(\alpha-v)$, where $\tilde c_v$ are the coefficients \textup{(1.3)} of $f$.
\end{lemma}

\begin{proof}
For real $s>1$, $(s-1)^\alpha F(s)/s=\bigl(((s-1)\zeta(s))^\alpha/s\bigr)G(s)$; the first factor is analytic at
$s=1$ and $G$ has $J$ one-sided derivatives at $1$, so by Leibniz's rule
$\tilde c_v=\sum_{i+j=v}\tilde c_j(\tau_\alpha)G^{(i)}(1)/i!$. And
$\kappa_j\binom{\alpha-1-j}i=\tilde c_j(\tau_\alpha)/(i!\,\Gamma(\alpha-j-i))$: this is
$\binom{\alpha-1-j}i=\Gamma(\alpha-j)/(i!\,\Gamma(\alpha-j-i))$ when $\alpha-j\notin\Z_{\le0}$, and both sides
vanish otherwise.
\end{proof}

\subsection{Assembly}
By the hyperbola method with both parameters $\sqrt x$,
\[
S_f(x)=\Sigma_1+\Sigma_2-\Sigma_3,\quad\Sigma_1=\sum_{n\le\sqrt x}g(n)T\Bigl(\frac xn\Bigr),\quad
\Sigma_2=\sum_{m\le\sqrt x}\tau_\alpha(m)M\Bigl(\frac xm\Bigr),\quad\Sigma_3=T(\sqrt x)M(\sqrt x).
\]
Write $\mathcal E=x(\log x)^{\Re\alpha-1-A}$. First, $\Sigma_3\ll x(\log x)^{\Re\alpha-1}(\log x)^{-A-1}=o(\mathcal E)$.

\emph{$\Sigma_1$.} By \eqref{eq:T} with $L=J+2$ (note $x/n\ge\sqrt x$) and $\sum|g(n)|/n<\infty$,
$\Sigma_1=x\sum_{j\le J+1}\kappa_jU(\alpha-1-j)+O(x(\log x)^{\Re\alpha-J-3})$. By Lemma~\ref{lem:U}, the terms
$\binom{\alpha-1-j}iG^{(i)}(1)(\log x)^{\alpha-1-i-j}$ with $v=i+j\le J$ give $x\sum_{v\le J}b_v(\log x)^{\alpha-1-v}$,
those with $v\ge J+1$ are $O(x(\log x)^{\Re\alpha-2-J})=o(\mathcal E)$, the terms $K_k(\alpha-1-j)$ with $j\ge1$ are
$O(x(\log x)^{\Re\alpha-2-A})$, and the errors are $O(x(\log x)^{\Re\alpha-1-A-\delta})$. So
\[
\Sigma_1=x\sum_{v\le J}b_v(\log x)^{\alpha-1-v}+\frac x{\Gamma(\alpha)}\sum_k\lambda_kK_k(\alpha-1)(\log x)^{\alpha-1-A_k}+o(\mathcal E).
\]

\emph{$\Sigma_2$.} For $m\le\sqrt x$, $\log(x/m)\ge\frac12\log x$. By Lemma~\ref{lem:g}(iii),
\[
\Sigma_2=x\sum_k\sum_{v\le J}\lambda_{k,v}(\log x)^{-A_k-1-v}V_{A_k+1+v}
+O\Bigl(\frac{x(\log\log x)^{2A+1}}{(\log x)^{2A+1}}\sum_{m\le\sqrt x}\frac{|\tau_\alpha(m)|}m\Bigr).
\]
The error is $\ll x(\log x)^{|\alpha|-2A-1}(\log\log x)^{2A+1}=o(\mathcal E)$, \emph{because $A>|\alpha|-\Re\alpha$}:
this is where the hypothesis of Theorem~9 is used, as in \cite[p.~316]{GK}. By Lemma~\ref{lem:V} the terms
$v\ge1$ are $O(x(\log x)^{\Re\alpha-A-2})$, and the terms $v=0$ give
$x\sum_k\lambda_k\mathcal J_{A_k+1}(\alpha)(\log x)^{\alpha-A_k-1}+o(\mathcal E)$.

\emph{Total.} By Lemma~\ref{lem:coeff} the main terms are $x\sum_{v\le J}\tilde c_v(\log x)^{\alpha-1-v}/\Gamma(\alpha-v)$.
The coefficient of $x(\log x)^{\alpha-1-A_k}$ is
\[
\frac{\lambda_k}{\Gamma(\alpha)}\Bigl[\FP\!\int_0^{1/2}u^{-A_k-1}(1-u)^{\alpha-1}\dd u
+\FP\!\int_0^{1/2}u^{\alpha-1}(1-u)^{-A_k-1}\dd u\Bigr]=\lambda_k\frac{\Gamma(-A_k)}{\Gamma(\alpha-A_k)}
\]
by Lemma~\ref{lem:beta} with $a=-A_k$ (not an integer, since $\Re A_k=A\notin\Z$). This proves
Theorem~\ref{thm:main}; the error is in fact $O(x(\log x)^{\Re\alpha-1-A-\eta'})$ for some $\eta'>0$.\qed

\begin{remark}[the changes to the printed proof]\label{rem:changes}
The proof above is that of \cite[pp.~315--317]{GK} with the following changes.
\begin{enumerate}[label=(\arabic*)]
\item The second sum of \cite[(6.7)]{GK} runs over $m\le x^{\vartheta}$; it should run over $m\le x^{1-\vartheta}$.
For $\vartheta<1/2$ the printed identity misses pairs; for $\vartheta>1/2$ it is true, because the inner sum is
empty when $m>x^{1-\vartheta}$, but the next step replaces the inner sum by the expansion of Lemma~10 for these
$m$ too. We take $\vartheta=1/2$, where the two agree.
(We write $\vartheta$ for the parameter that \GK\ call $\theta$, which also denotes $\arg\alpha$.)
\item The binomial expansion of $(\log(x/n))^{\alpha-j-1}$ is truncated at $i+j\le J$ with the error
$O(x(\log x)^{\Re\alpha-J-2})$ (p.~315). This is not correct: for $i>A$,
$\sum_{n\le x^\vartheta}g(n)(\log n)^i/n\sim\lambda_0(\vartheta\log x)^{i-A}/(i-A)$, so every $i>A$ contributes,
with $j=0$, at the order $x(\log x)^{\alpha-1-A}$. Lemma~\ref{lem:U} keeps the Taylor remainder and evaluates it
through Lemma~10.
\item In the display ``$\sum_{n\le x^\theta}\frac{g(n)}n(\log n)^i=(-1)^iG^{(i)}(1)-\frac{\theta^{i-A}/(A-i)}{(\log x)^{A-i}}+\dots$''
(p.~316) the second term lacks the factor $\lambda_0$. In the expression for $\gamma$ on p.~317 the factor
$-\ee^{i\theta}(\log2)^AG(1)=\lambda_0$ multiplies only the sum over $\ell$, and in the sum over $i$ the factor
$\vartheta^{i-A}$ of this display appears as $2^{A-i}$, its value at $\vartheta=1/2$.
\item In the second sum, the infinite series over $\ell$ obtained from Lemma~11 is summed without uniformity in
$\ell$; Lemma~\ref{lem:V} uses Lemma~11 only for finitely many $\ell$ and partial summation for the rest. The
series (with its factor $1/\Gamma(\alpha)$) is the finite part $\mathcal J_{A+1}(\alpha)$ at $\vartheta=1/2$.
\item With these changes the coefficient is $\lambda_0\Gamma(-A)/\Gamma(\alpha-A)$, which does not depend on the
hyperbola parameter, and $G(1)\ne0$ for every $\eps$. The closing argument (``$\gamma$ is a linear function in
$G(1)$, which in turn is a continuous function in the parameter $\eps$'', p.~317) is replaced by: $\gamma\ne0$ if
and only if $1/\Gamma(\alpha-A)\ne0$.
\item A notational point: the $\beta_v$ defined on p.~316 multiply $(\log x)^{\alpha-v-1}$ without the factor
$1/\Gamma(\alpha-v)$, so they equal $\tilde c_v/\Gamma(\alpha-v)$ (Lemma~\ref{lem:coeff}); the identification
$\beta_v=\tilde c_v$ refers to the normalisation of Theorem~9.
\end{enumerate}
\end{remark}

\section{Integral $A$, and what is left open}\label{sec:integral}

Theorem~9 is stated for every $A>|\alpha|-\Re\alpha$, including integral $A$, where Remark~1 of \GK\ notes that
the term $x(\log x)^{\alpha-1-A}$ is part of the series of main terms. Theorem~\ref{thm:obstruction} says nothing
there (see the remark at the end of Section~\ref{sec:obstruction}).

\begin{proposition}\label{prop:integral}
Let $A\in\Z_{\ge1}$, $\alpha\in\C$ and $A>|\alpha|-\Re\alpha$. Theorem~9 holds at $(\alpha,A)$ if
$\alpha-A\notin\Z_{\le0}$, and if $\alpha=0$.
\end{proposition}

\begin{proof}
Let $\alpha-A\notin\Z_{\le0}$, and let $f$ have Dirichlet series $\zeta(s)^\alpha(1-2^{-s})^u$ with $|\alpha-u|\le
K:=\max\{|\alpha|,1\}$. Then $\Lambda_f(p^\nu)=\alpha\log p$ for $p>2$ and $(\alpha-u)\log2$ for $p=2$, so
$|\Lambda_f|\le K\Lambda$ and $|f|\le\tau_K$; and $f$ satisfies $(\mathrm H_{\alpha,A'})$ for every $A'>0$. By
Theorem~1 of \GK\ with a non-integral $A'>A+K-\Re\alpha$,
$S_f(x)=x\sum_{j\le\lfloor A'\rfloor}\tilde c_j(\log x)^{\alpha-1-j}/\Gamma(\alpha-j)+o(x(\log x)^{\Re\alpha-1-A})$. The
terms $j<A$ are the main terms of Theorem~9 with $\beta_j=\tilde c_j$; the terms $j>A$ are
$O(x(\log x)^{\Re\alpha-2-A})$; the term $j=A$ is $\gamma x(\log x)^{\alpha-1-A}$ with
$\gamma=\tilde c_A/\Gamma(\alpha-A)$. Now $(s-1)^\alpha F(s)/s=Z(s)\exp(u\ell(s))$ with $Z(s)=((s-1)\zeta(s))^\alpha/s$,
$Z(1)=1$, $\ell(s)=\log(1-2^{-s})$ and $\ell'(1)=\log 2$; so $\tilde c_A=2^{-u}P(u)$ with $P$ a polynomial of degree
$A$ in $u$ with leading coefficient $(\log2)^A/A!$. Choose $u$ in the disc $|\alpha-u|\le K$ with $P(u)\ne0$; then
$\gamma\ne0$ since $1/\Gamma(\alpha-A)\ne0$.

For $\alpha=0$ take \eqref{eq:GKf} with $\theta=0$: then $f=g$, $|\Lambda_f|\le\Lambda$, and Lemma~10 of \GK\ (whose
proof does not need $A\notin\Z$) gives $S_f(x)=(\lambda_0+o(1))x(\log x)^{-1-A}$, with $\lambda_0\ne0$
(the proof that $G(1)\ne0$ in Lemma~\ref{lem:g}(i) does not use $A\notin\Z$); the main terms vanish because $1/\Gamma(-j)=0$.
\end{proof}

What remains open is the case $A\in\Z_{\ge1}$, $\alpha\in\Z\setminus\{0\}$, $\alpha\le A$ (and $A>|\alpha|-\alpha$):
there we know neither a proof nor a counterexample of Theorem~9 as printed. A formal Mellin computation suggests
that the construction \eqref{eq:GKf} then gives the printed form with $\gamma=(-1)^\alpha\lambda_0(A-\alpha)!/A!$,
the limit of $\lambda_0\Gamma(-A')/\Gamma(\alpha-A')$ as $A'\to A$; the same computation suggests that for integral $A$
and $\alpha-A\notin\Z_{\le0}$ that construction has a remainder of order $x(\log x)^{\Re\alpha-1-A}\log\log x$,
which is why Proposition~\ref{prop:integral} uses a different function. We have not proved either statement. We
also have not determined the true order of the remainder for the function \eqref{eq:GKf} at an exceptional point:
Theorem~\ref{thm:main} shows that it is $O(x(\log x)^{\alpha-1-A-\eta'})$ for some $\eta'>0$, and the same formal
computation suggests the order $x(\log x)^{\alpha-1-2A}$.

\section{Numerical checks}\label{sec:numerics}

The identities behind the constants were checked with PARI/GP 2.19.1 (the script \texttt{checks.gp} and its log
\texttt{checks.log} are in the folder \nolinkurl{papers/2026-gk-correction/ancillary/} of
\url{https://github.com/vincentmele/math-proofs}):
\begin{itemize}[leftmargin=*]
\item Lemma~\ref{lem:beta}, in the split form used in Section~\ref{sec:proof}, at $16$ pairs $(\alpha,A_k)$
(the lemma with $a=-A_k$), among them
the exceptional points $(\frac12,\frac12)$, $(\frac32,\frac32)$, $(\frac12,\frac32)$, $(-\frac12,\frac32)$,
$(\frac32,\frac52)$, $(\frac52,\frac52)$, non-real $\alpha$, and complex $A_k$; by quadrature (agreement to
$2\cdot10^{-28}$) and by termwise integration of the binomial series (agreement to $1.1\cdot10^{-74}$).
\item The expression for $\gamma$ of \cite[p.~317]{GK}, with $\lambda_0$ taken out of both sums (as printed it
multiplies only the sum over $\ell$; Remark~\ref{rem:changes}(3)) and with its factor $2^{A-i}$ as printed, at
$\vartheta=1/2$ and $\vartheta=2/5$ (a control that must fail): it differs from $\Gamma(-A)/\Gamma(\alpha-A)$ at all nine
real test
pairs with $\alpha\ne1$, and is nonzero at the six exceptional ones; for example at $(\frac12,\frac12)$ it is
$-0.4674$ at $\vartheta=1/2$ and $-0.6745$ at $\vartheta=2/5$, while the true value is $0$. With $\vartheta^{i-A}$ in
place of $2^{A-i}$ (the same at $\vartheta=1/2$) its value at $\vartheta=2/5$ is also nonzero at the six exceptional
pairs, for example $-0.8628$ at $(\frac12,\frac12)$.
\item $|\Gamma(-A+i)/\Gamma(-n+i)|$, the factor of $|\gamma_1|$ in Theorem~\ref{thm:exceptional} with $\tau=1$, at
$18$ exceptional points ($A\le9/2$, $n\le4$): its least and greatest values are $0.0110$ and $2.083$, rounded; and
$\Gamma(-A)/\Gamma(\alpha-A)$
vanishes there to working precision.
\end{itemize}
No computation of $S_f(x)$ itself is reported: at any accessible $x$ the terms $x(\log x)^{\alpha-1-A}$ and
$x(\log x)^{\alpha-1-A-\eta'}$ cannot be told apart.

\appendix

\section{The formalisation in Lean}\label{app:lean}

Theorem~\ref{thm:obstruction} and Corollary~\ref{cor:false} are formalised in Lean~4 (version 4.33.1, with Mathlib
at commit \texttt{0df444a}) as the mission GKObstruction of the Prove2Me platform,
\url{https://prove2.me/missions/8b53dc98-8f39-4182-a01f-b7adbbcfceb9}. Its definitions include those of
Section~\ref{sec:intro}: the exceptional points, the relation \eqref{eq:hdef}, and Theorem~9 and Corollary~8 of \GK\
as printed, with ``$f$ satisfying (1.2)'' read as $(\mathrm H_{\alpha,A})$. They use the definitions of the
platform's mission on \GK\ ($\tau_k$, the prime sum of (1.2), the coefficients (1.3)). The four goals of the mission are:
\begin{itemize}[leftmargin=*]
\item \nolinkurl{GKObstruction.theorem_1_1_a} and \nolinkurl{GKObstruction.theorem_1_1_b}:
Theorem~\ref{thm:obstruction}(a) and~(b);
\item \nolinkurl{GKObstruction.corollary_1_2}: Theorem~9 of \GK\ as printed fails at every exceptional point with
$A>|\alpha|-\Re\alpha$;
\item \nolinkurl{GKObstruction.corollary_1_2_corollary_8}: Corollary~8 as printed fails when $k-A\in\Z_{\le0}$ (with
$k\ge1$ and $A>0$ not an integer, as in Corollary~8).
\end{itemize}
Its milestones include:
\begin{itemize}[leftmargin=*]
\item \nolinkurl{not_printedTheorem9}: Theorem~9 as printed is false;
\item \nolinkurl{corollary_1_2_half} and \nolinkurl{corollary_1_2_corollary_8_examples}: the examples of
Corollary~\ref{cor:false};
\item \nolinkurl{lemma_2_1}, \nolinkurl{lemma_2_2} and \nolinkurl{lemma_2_3_expansion}: Lemmas~\ref{lem:dom}
and~\ref{lem:step1}, and Lemma~\ref{lem:laplace} in the form that the proof uses (for real $\beta$, with an
unnamed constant in place of $\Gamma(\beta)$).
\end{itemize}
Not formalised are the construction and the asymptotic formula of Sections~\ref{sec:construction}
and~\ref{sec:proof} (Theorems~\ref{thm:corrected}, \ref{thm:exceptional} and~\ref{thm:main} and
Corollary~\ref{cor:cor8}), Section~\ref{sec:integral}, and the numerical checks of Section~\ref{sec:numerics}.

The formal proof of Lemma~\ref{lem:step1} uses two theorems of the platform's mission on \GK:
\begin{itemize}[leftmargin=*]
\item \nolinkurl{GranvilleKoukoulopoulos.lemma_2_b}: the bound of \cite[Lemma~2(b)]{GK};
\item \nolinkurl{GranvilleKoukoulopoulos.section_2_continuation}: the continuation of \cite[Sect.~2]{GK}, which
gives the coefficients (1.3).
\end{itemize}
Their statements were published by the author; their proofs were written by another account of the platform. These
two proofs and the 25 of the mission were accepted by the platform's verifier; none of them has been refereed.

The repository \url{https://github.com/vincentmele/math-proofs} holds, in the folder
\nolinkurl{papers/2026-gk-correction/ancillary/lean/}, the statements as published, the accepted proofs, a Lake
project that builds them with stock Lean, and the record of its build: for each of the 27 theorems,
\texttt{\#print axioms} lists only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

This appendix and the sentences that refer to it are new in this version, which also clarifies the abstract, two
passages of Section~\ref{sec:intro}, Remark~\ref{rem:changes}(3) and Section~\ref{sec:numerics}, and names the version
of \cite{BT} that is cited; nothing else has changed since the version of 31 December 2026 (DOI
\href{https://doi.org/10.5281/zenodo.25820032}{10.5281/zenodo.25820032}).

\section*{AI assistance disclosure}

This note was written with Anthropic's Claude models, working as research agents under the author's direction.
A model session found the defect while reviewing formal statements of \cite[Sect.~6]{GK}, and a second, independent
session checked that session's proof of the statement of Theorem~\ref{thm:obstruction}(b), which takes a different
route from the one in Section~\ref{sec:obstruction}, and found it correct; it obtained the same value of $\gamma$ by a
Mellin-transform heuristic.
A third session wrote this note: the proofs (including part (a) of Theorem~\ref{thm:obstruction},
Theorems~\ref{thm:main} and~\ref{thm:exceptional} and Proposition~\ref{prop:integral}), the text and the numerical
checks. A fourth, independent session then checked every proof against the published paper, recomputed the
constants by different methods, and repaired the wording. Further sessions wrote the Lean formalisation of
Appendix~\ref{app:lean}; a separate session that saw only its formal statements restated them in words, for
comparison with this note. The author chose the question, directed the work and
is responsible for the content. The authors of \GK\ have not been contacted. The note has not been refereed.

\end{document}